\documentclass [12pt, a4paper]{amsart}

\usepackage{amsmath, accents} %

\usepackage{amssymb,amsxtra,amsfonts}
\usepackage{amsmath, accents} %
\usepackage{graphicx}
\usepackage{hyperref}

\usepackage{scalerel}   %
\def\apple{{\includegraphics[height=2ex]{apple3-eps-converted-to.pdf}}}

\usepackage{tikz}
\usetikzlibrary{arrows.meta, positioning, decorations.markings, calc}

\def\newprec{\mathbin{\includegraphics[height=1.5ex]{newprec2}}}  %

\def\newsucc{\mathbin{\includegraphics[height=1.5ex]{newsucc2}}}  %

\usepackage{xspace} 

\long\def\pb #1*/{}

\def\reE@DeclareMathSymbol#1#2#3#4{%
    \let#1=\undefined
    \DeclareMathSymbol{#1}{#2}{#3}{#4}}
\DeclareSymbolFont{symbolsC}{U}{txsyc}{m}{n}
\SetSymbolFont{symbolsC}{bold}{U}{txsyc}{bx}{n}
\DeclareFontSubstitution{U}{txsyc}{m}{n}
\reE@DeclareMathSymbol{\strictiff}{\mathrel}{symbolsC}{76}

\newcommand\beq{\begin{equation}}
\newcommand\eeq{\end{equation}}
\newcommand\bal{\begin{align*}}
\newcommand\eal{\end{align*}}   
\newcommand\bmx{\left(\begin{matrix}}
\newcommand\emx{\end{matrix}\right)}
\newcommand\bsmx{\left(\begin{smallmatrix}}
\newcommand\esmx{\end{smallmatrix}\right)}
\newcommand\bmxnp{\begin{matrix}}
\newcommand\emxnp{\end{matrix}}
\newcommand\bsmxnp{\begin{smallmatrix}}
\newcommand\esmxnp{\end{smallmatrix}}

\let\emptyset\varnothing

\newcommand{\wt}{\widetilde}

\DeclareMathSymbol{\widehatsym}{\mathord}{largesymbols}{"62}
\newcommand\lowerwidehatsym{%
  \text{\smash{\raisebox{-1.3ex}{%
    $\widehatsym$}}}}
\newcommand\fixwidehat[1]{%
  \mathchoice
    {\accentset{\displaystyle\lowerwidehatsym}{#1}}
    {\accentset{\textstyle\lowerwidehatsym}{#1}}
    {\accentset{\scriptstyle\lowerwidehatsym}{#1}}
    {\accentset{\scriptscriptstyle\lowerwidehatsym}{#1}}
}

\newcommand{\wh}{\fixwidehat}

\newcommand{\usm}[1]{\underline{\smash{#1}}}

\newcommand{\acknowledgments}[1]{
\ 
 
  \ 

\tiny 
\noindent{\bf Acknowledgments.}
#1

\normalsize
}

\renewcommand{\d}{\partial}

\newcommand{\bSi}{{\bf \Si}}

\newcommand{\st}{\ \bigl\vert\ }

\providecommand{\<}{\langle}
\renewcommand{\>}{\rangle}

\def\part#1{\frac{\partial\phantom{q}}{\partial#1}}

\DeclareFontFamily{U}{wncy}{}
\DeclareFontShape{U}{wncy}{m}{n}{<->wncyr10}{}
\DeclareSymbolFont{mcy}{U}{wncy}{m}{n}
\DeclareMathSymbol{\Sh}{\mathord}{mcy}{"58} 

\usepackage{xparse}
\NewDocumentCommand{\dn}{e{_^}}{
  _{\IfValueT{#1}{#1}\vphantom{\smash[b]{|}}}
  ^{\IfValueT{#2}{#2}\vphantom{\smash[t]{|}}} }

\newcommand{\MDR}{\mathcal{M}_{\text{\rm DR}}}

\newcommand{\MB}{\mathcal{M}_{\text{\rm B}}}

\newcommand{\Rk}{\mathop{\rm Rk}}

\newcommand{\Ram}{\mathop{\rm Ram}} 

\DeclareMathOperator{\Hom}{Hom}         

\newcommand{\SL}{{\mathop{\rm SL}}}

\newcommand{\GL}{{\mathop{\rm GL}}}

\newcommand{\diag}{{\mathop{\rm diag}}}

\newcommand{\ba}{{\bf a}}

\newcommand{\bfb}{{\bf b}}

\newcommand{\bH}{{\bf H}}

\DeclareSymbolFont{bbold}{U}{bbold}{m}{n}
\DeclareSymbolFontAlphabet{\mathbbold}{bbold}

\newcommand{\IA}{\mathbb{A}}

\newcommand{\IC}{\mathbb{C}}

\newcommand{\II}{\mathbb{I}}

\newcommand{\IN}{\mathbb{N}}

\newcommand{\IP}{\mathbb{P}}                                     
                           
\newcommand{\IR}{\mathbb{R}}                           
\newcommand{\IS}{\mathbb{S}}

\newcommand{\IV}{\mathbb{V}}

\newcommand{\cA}{\mathcal{A}}

\newcommand{\cC}{\mathcal{C}}

\newcommand{\cG}{\mathcal{G}}

\newcommand{\cI}{\mathcal{I}}

\newcommand{\cQ}{\mathcal{Q}}       

\providecommand{\cR}{}
\renewcommand{\cR}{\mathcal{R}}

\usepackage[mathscr]{euscript}

\newcommand{\be}{\beta}
\newcommand{\ga}{\gamma}

\newcommand {\eps}{\varepsilon}

\newcommand{\Si}{\Sigma}
\newcommand{\Th}{\Theta}

\makeatletter
 \newlength{\typesize}
\makeatother

\newlength{\vvoff}
\newlength{\hhoff}

\def\mapright#1{\smash{
        \mathop{\longrightarrow}\limits^{#1}}}

\newcommand{\pf}{\begin{bpf}}

\newcommand{\pfms}{\begin{bpfms}}
\newcommand{\epf}{\end{bpf}\hfill$\square$\\}           
\newcommand{\epfms}{\end{bpfms}\hfill$\square$\\}       

\newcommand{\idea}{\begin{bidea}}

\newcommand{\eidea}{\end{bidea}\hfill$\square$\\}           

\newcommand{\sk}{\begin{bsk}}    

\newcommand{\esk}{\end{bsk}\hfill$\square$\\}           
\newcommand{\sketch}{\begin{bsketch}}

\newcommand{\esketch}{\end{bsketch}\hfill$\square$\\}

\newtheorem {hypo}{\bf\hspace{-\parindent}Hypothesis}
\newtheorem {thm}[hypo]{Theorem}   
\newtheorem {prop}[hypo]{Proposition}

\theoremstyle{definition}\newtheorem {defn}[hypo]{Definition}
\theoremstyle{definition}
\theoremstyle{definition} 
\theoremstyle{remark}\newtheorem{rmk}[hypo]{Remark}
\theoremstyle{remark}

\begin{document}

\title{Fundamental groups of wild Riemann surfaces}
\author{Philip Boalch}%

\begin{abstract}
We review the definition 
of the fundamental group (and groupoid) of a wild Riemann surface,  taking into account the hidden tangential singularities first discovered by Stokes, and prove it is well-defined.  
This leads on to the basic fact that any meromorphic 
connection on a Riemann surface
canonically determines a representation of the 
fundamental group of the underlying wild Riemann surface, 
its Stokes representation.  
This is a convenient intrinsic rephrasing, 
suitable for moduli theory and isomonodromy, 
of the version of the Stokes--Birkhoff--Riemann--Hilbert correspondence due to Martinet--Ramis and Loday-Richaud  using multisummation ideas of \'Ecalle
(generalising the original works of Stokes and Birkhoff).

\end{abstract}

\maketitle

\section{Introduction}

Fix a compact Riemann surface $\Si$, 
an integer $n\ge 1$ and a finite subset $\ba\subset \Si$.

Then any meromorphic connection $(E,\nabla)$ on a rank $n$ vector bundle $E$ with poles contained in $\ba$
canonically determines a group representation 
$$\rho:\pi_1(\Si\setminus \ba,b)\to \GL(E_b)\cong \GL_n(\IC)$$
for any basepoint $b\in \Si\setminus \ba$, the  
{\bf tame monodromy representation} of the connection.
Here $E_b\cong \IC^n$ is the fibre of $E$ at $b$, and the representation arises by parallel translation of vectors in $E_b$ around loops in $\Si\setminus \ba$. 
Each loop $\ga$ leads to a monodromy/Galois 
automorphism $T_\ga\in \GL(E_b)$.

Rank $2$ examples appeared in work of Riemann (1857) and 
Poincar\'e  (1884), and led to the famous {\em Riemann problem} that was renamed as Hilbert's 21st problem in 1900, leading to much work on nonabelian fundamental group representations. 
In genus zero the basic idea is extremely alluring
due to the matching of dimensions between the space of Fuchsian systems and  fundamental group representations, as noted by Hilbert.  
This led to the Riemann--Hilbert correspondence for regular singular meromorphic connections  
and the analytic isomorphism
$$\MDR(\Si,\ba,n)\ \mapright{\cong}\  \MB(\Si,\ba,n)$$
giving the comparison isomorphism between De\,Rham and Betti moduli spaces in nonabelian cohomology, that is still of much interest.

A vast, subtle, generalisation of this story  
arises if the connections are allowed to have poles of
arbitrary order: can one generalise the notion of 
monodromy representation to classify 
{\em irregular}  connections?  
Such ``wild'' monodromy representations 
 were defined for rank two connections  
by Stokes in papers 1857-1902, 
and in 1913 Birkhoff defined generalised 
monodromy data for generic connections of any rank, giving the 
desired matching of dimensions.
In brief Stokes  discovered ``tangential singularities'' 
hidden in the pole of 
any irregular meromorphic connection of rank two:
at each pole a meromorphic connection determines a  
finite number of {\bf singular directions}, 
as well as a graded local system of formal solutions (on a small punctured disk at the pole)
constructed (in general)  using divergent power series. 
Then the connection determines a (canonical) 
way to glue the formal solutions to analytic solutions 
in the interior of the surface, away from the singular directions. 
These Stokes gluing maps (sometimes called ``exact asymptotics'') are the key to the story 
(they are equivalent to having preferred/canonical bases of solutions between singular directions). 
All combined this yields the Stokes/wild monodromy representation
and in particular the Stokes automorphisms: new monodromy/Galois automorphisms attached to each singular direction,
obtained by going around the tangential singularity,   
giving a factorisation of the local monodromy around the pole.
Even the case of polynomial systems  (genus zero with one pole) 
is extremely interesting, cf. \cite{sibuya1975, fikn, diags}. 

In a flurry of work 1976-1991 this story was extended to 
the general case, 
in several different ways, 
by Sibuya, Malgrange, Jurkat,  Deligne, \'Ecalle, Balser, Lutz, Babbitt, Varadarajan,  Martinet, Ramis, Loday-Richaud, Braaksma 
\cite{
SibBk, 
BJL79, 
sibuya77,
Mal79, 
jurkat78,
deligne78, 
BJLformal,
BJLproper,
Mal-irregENSlongplusnote,
Ecalle81,
BV89,
MR91, 
L-R91, 
BBRS91, 
braaksma91}. 
This is deep and surprising---much more involved than the generic (or rank two) settings understood decades earlier. 
This work could be viewed as climbing several different peaks  
in a beautiful mountain range 
(see the discussion of the different approaches in 
\cite{even-euler, tops} and compare the books 
\cite{vdp-singer-dgt.book, L-R16, SibBk, BV89, 
sabbahStSt}).

\noindent{\bf Topological viewpoint.} 
Motivated by the desire to do geometry on spaces of 
Stokes representations we were led to the 
following viewpoint,  
suitable for moduli theory and gauge theory 
(irregular isomonodromy/wild nonabelian Hodge), 
modelled on the tame setting, 
Stokes' paper \cite{stokes1857}, 
Martinet--Ramis'  \cite{MR91} 
(and close to
\cite{birkhoff-1913, BJL79, jurkat78, JMU, L-R94, ramispaul}). 
The main innovation is to define and fix the irregular classes
at the start.

Fix a compact Riemann surface $\Si$, 
an integer $n\ge 1$ and a finite subset $\ba\subset \Si$.

($\bullet$1) Any meromorphic connection $(E,\nabla)$ on a rank $n$ vector bundle $E$ with poles in $\ba$
determines an {irregular class} $\Th_a=[\nabla]_a$ 
(of rank $n$) at each point $a\in \ba$.

($\bullet$2) A triple $\bSi=(\Si, \ba, \Th)$ is called a (rank $n$) wild Riemann surface, where $\Th=\{\Th_a\st a\in \ba\}$ 
is the collection of rank $n$ irregular classes. 

($\bullet$3) For any basepoint $b\in \Si\setminus \ba$ there is a finitely generated group
$$\pi_1(\bSi,b)$$
the {\bf fundamental group} of the  wild Riemann surface $\bSi$.
If the irregular classes are trivial or $n=1$ then 
$\pi_1(\bSi,b) = \pi_1(\Si\setminus \ba,b)$, but in general there is an extra generator for each tangential singularity. 

($\bullet$4) Any connection  on $\bSi$ 
(i.e. a meromorphic connection $(E,\nabla)$ with the given irregular classes, as above)
canonically determines a representation
$$\rho: \pi_1(\bSi,b)\to \GL(E_b)\cong \GL_n(\IC)$$
of the wild surface group $\pi_1(\bSi,b)$.  
Similarly for any finite subset 
$\bfb\subset \Si\setminus \ba$ there is a groupoid
$$\Pi_1(\bSi,\bfb)$$
the {fundamental groupoid} of the  wild Riemann surface,
and more generally we will also allow some of the points $\bfb$ 
to be {\em tangential basepoints} at  points of $\ba$ (see below).
There is also a universal fundamental groupoid $\Pi_1(\bSi)$
incorporating all possible basepoints, as in the tame setting.
See \cite{twmcg} (and \cite{smid}) 
for more on the motivation for this viewpoint, that led to the wild nonabelian Hodge correspondence of \cite{wnabh}   
(in brief: {\em all the Painlev\'e-type  differential equations are nonabelian Gauss--Manin connections for families of wild Riemann surfaces}). 

The aim of this note is to spell out the definition of 
these fundamental groups and groupoids  
of wild Riemann surfaces, 
and to show they 
do not depend on auxiliary choices,
giving a more leisurely introduction to this viewpoint  
than was possible in the articles 
\cite{smid, gbs, p12, twcv, tops, by-poly}.  
The example below should clarify that this formalises
 Stokes' original viewpoint (that we first learnt of from Martinet--Ramis).

The key step is to carefully define the tangential punctures
accounting for the tangential singularities hidden in the poles
of irregular connections, and show that the 
resulting fundamental group(oid)s do not depend on any choices. 

\section{Stokes' Stokes representation of the Airy equation}

As a warm-up it is good to have in mind a concrete example.
Here is the topological description of some of Stokes' 1857 
computations \cite{stokes1857}. 
The Airy differential equation, 
as discovered by Stokes, is the second order algebraic linear differential equation on the complex $x$-plane given by: 
\beq\label{eq: stokesairy} 
 y'' = 9x y.
 \eeq
This has just one singularity, 
an irregular singularity at $\infty$.
Any local solution $y$ extends uniquely to  
an entire function $y:\IC\to \IC$.
The modern normalisation ($y''=xy$) 
is slightly different but Stokes' is more convenient here. 

A short computation will show that the formal solutions 
of \eqref{eq: stokesairy} 
at $\infty$ involve the exponential factors 
$\exp(\pm 2x^{3/2})$, as in \cite{stokes1857} (20) (and p.\pageref{fsolns} below). 
This gives the rank $2$ irregular class consisting of one 
Stokes circle $\<2x^{3/2}\>$ (essentially the germ at $\infty$ of the Riemann surface of the Fabry functions $\pm2x^{3/2}$):

$\bullet$\  
The irregular class of \eqref{eq: stokesairy} 
at $x=\infty$ is $\Th=\<2x^{3/2}\>$.

Thus the Airy curve is the triple:  
$$\bSi = \bSi_{\text{Airy}}=(\IP^1,\infty,\<2x^{3/2}\>).$$
This is the wild Riemann surface underlying 
the Airy equation \eqref{eq: stokesairy}.

The singular directions 
are the directions where the 
growth/decay of the two branches of the 
exponential factors $\exp(\pm 2x^{3/2})$ have maximal difference, 
given by the three directions 
$$\arg(x)\in \IA := \{0, \pm 2\pi/3\}$$ 
at $\infty$. 
This is transparent if we follow Stokes and draw the Stokes diagram, indicating the dominance ordering of the two branches, as in Fig. \ref{fig: stokesdiag}, 
projecting the Stokes circle to the plane. 
See also the application for drawing many similar examples of Stokes diagrams 
\href{https://webusers.imj-prg.fr/~philip.boalch/stokesdiagrams.html}{(here)}.

\begin{figure}[h]
	\resizebox{5cm}{!}{\includegraphics[width=5cm]{stokes.png}}
	\caption{The Stokes diagram of the Airy equation, from \cite{stokes1857} p.116.}\label{fig: stokesdiag} 
\end{figure}

The fundamental group of the Airy curve
is defined by taking the real oriented blow-up 
$\wh \Si\to \IP^1$ of the Riemann sphere at $\infty$ to yield a closed disk  $\wh \Si$ 
($\cong$ the radial compactification of $\IC$), and then removing a tangential puncture near each singular direction
to get an auxiliary surface 
$\wt \Si\subset \wh \Si$, 
as in Fig. \ref{fig: Airy group}. 
Stokes' main construction in \cite{stokes1857}
defines a local system on $\wt \Si$, 
the Stokes local system $\IV$ of the Airy equation.
Thus we define the fundamental group of the Airy curve $\bSi$ to be that of $\wt \Si$:
$$\pi_1(\bSi,b):=\pi_1(\wt \Si,b)$$
and then Stokes' computations in \cite{stokes1857} 
yield a rank two 
representation $\rho$ %
of the fundamental group $\pi_1(\bSi,b)$, 
the Stokes representation of \eqref{eq: stokesairy}.
In this example (due to the rigidity of the Airy equation)
$\rho$ may be computed explicitly, 
as in Thm. 
\ref{thm: stokes rep of Airy one basepoint}.

\begin{figure}[h]
   \centering
   \input{annulusA1.pdf_t}
   \caption{The auxiliary surface $\wt \Si$ and 
   generators of the fundamental group  
   $\pi_1(\bSi_{\text{Airy}},b)$ of the Airy curve, with one tangential basepoint $b$.}\label{fig: Airy group}
\end{figure}

\begin{thm}\label{thm: stokes rep of Airy one basepoint}
The fundamental group $\pi_1(\bSi,b)$ 
of the Airy curve is generated by the four loops 
$\ga_\d,\ga_1,\ga_2,\ga_3$ as in Fig. \ref{fig: Airy group},
subject to the relation 
$$\ga_\d\circ \ga_3 \circ \ga_2\circ \ga_1 \simeq 1.$$
In the basis $\wh \varphi=(\wh y_-,\wh y_+)$ of the fibre 
$\IV_b$ that Stokes chose, the Stokes representation
$$\rho:\pi_1(\bSi,b)\to \SL_2(\IC)$$
of the Airy equation \eqref{eq: stokesairy} is given by the matrices
$$
\rho(\ga_\d)=h=\bmx 0 & -i \\ -i & 0 \emx, \ 
\rho(\ga_1)=\rho(\ga_3)=\bmx 1 &  i \\ 0 & 1\emx,\ 
\rho(\ga_2)=\bmx 1 &  0 \\ i & 1\emx
$$
so that the following wild monodromy relation holds 
(where $S_k=\rho(\ga_k), k=1,2,3$): 
$$hS_3S_2S_1=1.$$
\end{thm}

\pf
Recall the basis of formal solutions at $\infty$ 
from Stokes  \cite{stokes1857} (20):
$$\wh y_- = x^{-1/4}\exp(-2x^{3/2})\left(
1-\frac{1.5}{1.144x^{3/2}}+
\frac{1.5.7.11}{1.2.144^2 x^{3}}-
\frac{1.5.7.11.13.17}{1.2.3.144^3x^{9/2}}+\cdots
\right)$$ \label{fsolns}
$$\wh y_+ = x^{-1/4}\exp(2x^{3/2})\left(
1+\frac{1.5}{1.144x^{3/2}}+
\frac{1.5.7.11}{1.2.144^2 x^{3}}+
\frac{1.5.7.11.13.17}{1.2.3.144^3x^{9/2}}+\cdots
\right).$$
The ``descending series'' appearing here are divergent.
In the halo at $\infty$ 
(the grey annulus in Fig. \ref{fig: Airy group})
the Stokes local system is the rank $2$ 
local system whose sections 
are the two leading functions here:
$$
y_- = x^{-1/4}\exp(-2x^{3/2}),\qquad
y_+ = x^{-1/4}\exp(2x^{3/2}).
$$
(We view these functions as being ``marked'' by the corresponding divergent series.)
As they are continued around the loop $\ga_\d$ in a positive sense, starting at $b$ with $\arg(x)=\pi/2$, 
observe that they undergo the transformation:
$$(y_-,y_+)\mapsto (y_-,y_+)h,\qquad h=\bmx 0 & -i \\ -i & 0\emx$$
giving the formal monodromy $\rho(\ga_\d)=h$.

In this example this is enough to determine 
the full monodromy/Stokes representation $\rho$, 
as follows 
(this deduction can by traced back to Furry 1947 \cite{furry1947}
but the result itself is due to Stokes 1857 \cite{stokes1857}).
It leads to the wild monodromy relation:
$$
\bmx 1 & i  \\ 0 & 1 \emx
\bmx 1 & 0  \\ i & 1 \emx
\bmx 1 & i  \\ 0 & 1 \emx  = 
\bmx 0 & i \\ i & 0 \emx
$$
that is quite well-known \cite{stokes1857, furry1947, budden, MR89, heading, gurarii-lucy2003}.

To deduce this we first recall the Stokes arrows and how they determine the form of the Stokes matrices 
$S_i=\rho(\ga_i), i=1,2,3$.

Looking at Fig. \ref{fig: stokesdiag} the Stokes arrows lie over the three singular directions and express the maximal dominance ordering there:
for example at $\arg(x)=0$ there is a Stokes 
arrow $B \to a$. 
The points $a,B$ in the Stokes diagram 
correspond to the two Fabry functions 
$\pm 2x^{3/2}$ at $\arg(x)=0$, 
and so this Stokes arrow can be written as:
$$2x^{3/2} \,\newsucc_0 \, -2x^{3/2}$$
expressing the fact that $\exp(2x^{3/2})$ 
dominates $\exp(-2x^{3/2})$  
near $\infty$ along the positive real axis $\arg(x)=0$ 
(and the ratio $\exp(-4x^{3/2})$ has maximal decay there).
In terms of the Stokes matrix $S_1=\rho(\ga_1)$ around the tangential puncture this implies
$$S_1\in U_+= \left\{\bmx 1 & * \\ 0 & 1 \emx \right\}
\subset \GL_2(\IC).$$ 
Intrinsically the fibre is graded by set 
$\{-2x^{3/2},+2x^{3/2}\}$ of Fabry functions
and the star here corresponds to a linear map along the Stokes arrow.
In brief the transport around the loop $\ga_1$ 
 transports the basis of formal solutions from $b$ to 
 $\arg(x)=-\eps$, takes the Stokes gluing of it there, 
 to get a
  basis of analytic solutions, and then compares 
  that basis with the basis obtained by 
  taking the Stokes gluing at $\arg(x)=+\eps$
  (where $\eps$ is a small positive real number). 
Similarly $S_2=\rho(\ga_2)\in U_-, S_3=\rho(\ga_3)\in U_+$.
This is just expressing what Stokes is doing in 
\cite{stokes1857} (see also the general definition of Stokes arrows/Stokes gluing in \cite{tops}, 
rephrasing \cite{MR91}). 
The key point is that the action of  $S_1$ fixes the solution that is smaller at $\arg(x)=0$ and  adds a multiple of the smaller solution onto the bigger one.

Given the form of the Stokes 
matrices $S_i$, the relation $S_3S_2S_1=h^{-1}$
becomes:
\beq\label{eq: general airy relation}
\bmx 1 & a \\ 0 & 1 \emx
\bmx 1 & 0 \\ b & 1 \emx
\bmx 1 & c \\ 0 & 1 \emx
=
\bmx 0 & i \\ i & 0 \emx\eeq
for some constants $a,b,c\in \IC$.
Expanding this out and solving the four resulting equations:
$$1+ab=0=1+bc,\quad b = i =a+c+abc$$ 
 leads to 
the unique solution $a=b=c=i$.
This deduction is equivalent to that in 
\cite{furry1947} (10)-(15) p.363.

\epf

\begin{rmk}
Note that 
the general wild monodromy relation here 
\beq\label{eq: general airy relation2}
\bmx 1 & a \\ 0 & 1 \emx
\bmx 1 & 0 \\ b & 1 \emx
\bmx 1 & c \\ 0 & 1 \emx
=
\bmx 0 & p \\ q & 0 \emx\eeq
with $a,b,c\in \IC, p,q\in \IC^*$
is one of the central equations in Lie theory.
The space of solutions, the wild representation variety 
$\cR=\Hom_\IS(\pi_1(\bSi,b),\GL_2(\IC))$  
of the Airy curve $\bSi$ based at $b$, is a copy of $\IC^*$, 
and is a torsor for the diagonal conjugation action of the torus 
$\diag(1,*)\subset \GL_2(\IC)$.  
For example it defines Tits's famous trijection 
\cite{titsstrconstants} p.25, and about which 
Faltings wrote 
``...everything comes down to this famous all important formula''
\cite{faltingsloop} p.53 
(although usually it is not recognised as a 
wild monodromy relation), as noted in \cite{by-poly}.
\end{rmk}

\begin{rmk}
The full computations that Stokes does in \cite{stokes1857}
are more involved since 
he also takes a standard basis of solutions at $0$
and computes the transport of the Stokes local system 
along all possible paths from $0$ to the tangential 
basepoint $b$ at $\infty$. 
\end{rmk}

\begin{rmk}
As noted in the introduction, 
the multisummation story leads to 
a canonical notion of Stokes automorphism, generalising those of Stokes above (and those of Birkhoff).   
The intrepid reader should beware that 
before this was fully understood (by J.-P. Ramis), 
some authors used a {\em different} non-canonical notion of ``pseudo-Stokes automorphisms'',  
e.g. as in Sibuya's note \cite{sibuya77}, leading to the Malgrange--Sibuya cohomological approach
(they stem from comparing {\em any} pair of nearby splittings of the Stokes filtrations, not necessarily the canonical Stokes gradings).
This story is vastly simplified by using the canonical Stokes gradings and automorphisms, 
leading to the notion of Stokes local system, 
adapting \cite{MR91, L-R94} 
(see the further discussion and characterisation 
in \cite{tops}).
\end{rmk}

\begin{rmk}
The Stokes gluing maps are (confusingly) written as equalities in the main statement (25) p.119 of \cite{stokes1857}. They give the Stokes local system/new Galois automorphisms etc (and nowadays may be understood as coming from Borel/multisummation). 
This is a limiting version of how the optimal truncations considered in \cite{stokes1857} actually behave (the Berry smoothing \cite{berrysmoothing} gives a rigorous, more accurate, description of them, 
but is conceptually different to the rigorous 
Stokes gluing maps/Stokes discontinuities used here).  
\end{rmk}

\section{General topological set-up}\label{sn: top setup}

Let $\Si$ be any compact oriented surface (real $2$-manifold), and 
$\ba\subset \Si$ a finite subset.

Let $\d_a\cong S^1$ be the circle of real oriented directions
in $\Si$ at $a\in \Si$, so that
$$\d_a=(T_a\Si\setminus\{0\})/\IR_{>0}$$
where $T_a\Si\cong \IR^2$ is the tangent space at $a$ and $\IR_{>0}$ acts by scalar multiplication. 
Write 
$$\d=\bigsqcup_{a\in \ba} \d_a$$
for the collection of all these circles. 
Suppose we are also given a finite subset 
$$\IA\subset \d$$
of such  directions, the ``singular directions'', 
so we have a triple:
$$\bSi:=(\Si,\ba,\IA).$$

Our aim is to associate a fundamental 
groupoid to the ``topological'' triple $\bSi$.
(We will recall later (\S\ref{sn: fgwrs}) 
how a wild Riemann surface
determines such a triple, thus defining its fundamental groupoid.)

Let $\Si^\circ=\Si\setminus \ba$ be the punctured surface, and let 
$\be:\wh \Si\to \Si$ be the real oriented blow-up of $\Si$ at $\ba$. Thus  $\wh \Si$ is a compact surface with boundary 
$\d$, obtained by replacing the points $\ba$ by the directions 
$\d$.  
Note that $\wh \Si \setminus \d$ is  homotopy equivalent to $\wh \Si$, 
and the map $\be$ restricts to an isomorphism 
$\wh \Si\setminus \d\to \Si^\circ$.

For each singular direction $d\in \IA$ choose a 
point $e(d)\in \Si^\circ$ in the interior and an embedded path 
in $\wh \Si$ (called a \usm{cilium}) from $d$ to $e(d)$. 
The only condition is that these paths (the  \usm{cilia}) do not cross each other (or themselves).

\index{cilium, cilia}
\index{tangential punctures}

Define the \usm{auxiliary surface} $\wt \Si$ 
of  $\bSi$
(determined by the cilia) 
to be the surface 
$$\wt \Si := \wh \Si\setminus e(\IA)$$
obtained by removing all the points $e(d)$ (the
 \usm{tangential punctures}) from $\wh \Si$
 for each singular direction $d\in \IA$.

\begin{figure}[h]
   \centering
   \input{irregcurve72.pdf_t}
   \caption{The auxiliary surface $\wt\Si$ (figure taken from \cite{gbs}).}\label{fig: irreg curve}
\end{figure}

\begin{defn}
The \usm{fundamental groupoid} of $\bSi$ 
is the fundamental groupoid of 
the auxiliary surface $\wt \Si$:
$$\Pi_1(\bSi) := \Pi_1(\wt \Si).$$
\end{defn}

For background on fundamental groupoids of topological 
spaces see \cite{Brown1967, Brown2006}. 
Similarly suppose we choose a finite set $\bfb\subset \wh \Si$ 
of basepoints. This is partitioned into two types of basepoints: the tangential basepoints  $\bfb_\d=\bfb \cap \d\subset \d$
and the interior basepoints $\bfb^\circ=\bfb\cap \Si^\circ$.

\begin{defn}\label{defn: pi1 of toptrip}
The \usm{fundamental groupoid} of $\bSi$ with basepoints $\bfb$  
is the fundamental groupoid of 
the auxiliary surface $\wt \Si$:
$$\Pi_1(\bSi,\bfb) := \Pi_1(\wt \Si,\bfb).$$
Here we suppose the cilia do not meet the interior basepoints $\bfb^\circ$. 
\end{defn}

If $\bfb=b$ is just one point this gives the fundamental group:
$\pi_1(\bSi,b) := \pi_1(\wt \Si,b).$

The main statement then is that these group(oid)s 
only depend on $\bSi$ (and the basepoints $\bfb$):

\begin{thm}\label{thm: unique fgp}
The groupoids $\Pi_1(\bSi)$ and $\Pi_1(\bSi,\bfb)$
are well-defined, independently of the 
choice of cilia and locations of the tangential punctures.
\end{thm}

We will show that 
for any two choices of cilia there is a canonical 
isomorphism between the corresponding groupoids.

The first step is to give an alternative, canonical, 
definition of auxiliary surface:
Let $\d'$ be a second copy of $\d$, so that  
$\d'=\bigsqcup_{a\in \ba} \d'_a$ 
is a disjoint union of circles, 
one for each point $a\in \ba$, and we are given a homeomorphism 
$\phi:\d'\mapright{\cong} \d$
with the original collection $\d$ 
of circles of directions.

\begin{defn}[\cite{tops} Rmk 8.4, 2]
The  
\usm{non-Hausdorff auxiliary surface} $\wt \Si'$ 
determined by $\bSi$ is the topological space 
obtained by gluing 
$\d'$ to $\d\subset \wh \Si$ away from the 
singular directions $\IA\subset \d$. In other words:
$$\wt \Si' := (\wh \Si \sqcup \d')/\sim$$
where the gluing relation $\sim$ is defined as follows:
If $p\in \wh \Si$ and $q\in \d'$ then
$$p\sim q \quad \Longleftrightarrow \quad p = \phi(q) \in \d\  \text{ and }\ p\not\in \IA.$$
\end{defn}

Using this non-Hausdorff space Thm. \ref{thm: unique fgp}  may be proved as follows. 

\pfms(of Thm. \ref{thm: unique fgp}). 
Contracting the cilia  leads to  
an identification of the fundamental group(oid)s of 
$\wt\Si$ and $\wt \Si'$, 
since this determines a weak homotopy equivalence 
$\wt\Si \to \wt \Si'$ and this identifies 
the fundamental groups and groupoids. 
More details on exactly how this works are 
given in Appendix \ref{Apx: weakhtpy}.

This weak homotopy equivalence  with $\wt \Si'$
holds for any choice of cilia and 
thus the possibly different fundamental groupoids 
(for two choices of cilia) are canonically identified.
\epfms

\section{Fundamental groupoids of wild Riemann surfaces}\label{sn: fgwrs}

In the previous section we defined the fundamental groupoids of topological  triples $(S,\ba,\IA)$,  
where $S$ is a real $2$-manifold and $\IA$ is a finite set of real oriented tangent directions at the points of a finite subset 
$\ba\subset S$.
(Here we change notation slightly and reserve the symbol 
$\Si$ for a Riemann surface.)

Thus to define the fundamental groupoid of 
a wild Riemann surface we just need to 
recall how a wild Riemann surface determines a topological triple, and take the fundamental groupoids of that.
Thus we'll briefly recall the definition of the singular directions $\IA$ of a wild Riemann surface.

\subsection{Rank $n$ wild Riemann surfaces}

Let $\Si$ be a compact Riemann surface, $a\in \Si$ a point
and $\d$ the circle of real oriented directions at $a$.

For each direction $d\in \d$ the set $\cI_d$ of Fabry functions is well-defined (see e.g. \cite{twmcg}).
As $d$ varies the sets $\cI_d$ assemble to form the fibres of a covering space
$$\pi: \cI\to \d$$
i.e. a local system of sets, the exponential local system.
If we choose a local coordinate $z$ vanishing at $a$ 
and a branch of $\log(z)$ spanning the direction $d$ then there is a bijection
$$\cI_d\cong \bigcup_{r=1}^\infty x_r \IC[x_r], \qquad 
x_r:=z^{-1/r} := \exp(-\log(z)/r).$$

A \usm{Stokes circle} at $a$ is a connected component 
$I\subset \cI$ of the cover $\cI$ (all the components are circles). 
Each Stokes circle has a ramification number
$$\Ram(I) = \text{ the degree of the finite covering map } 
\pi:I\to \d.$$

For example the Stokes circle $I=\<2x^{3/2}\>$ of the Airy equation $y''=9xy$ has ramification $2$.

Any Stokes circle $I$ has a distinguished 
finite subset $\apple(I)\subset I$, the points of maximal decay
where the functions $\exp(q)$ have maximal decay at $a$,  
as the argument varies
(e.g. the points $a,b,c$ marked on the Stokes diagram by Stokes in Fig. \ref{fig: stokesdiag}).
In brief a point $q\in \cI_d$ is a point of maximal decay if, when written as $q=\sum_1^k a_ix_r^i$ (for some $r$), 
the lead term $a_kx_r^k\in \IR_-$ 
(along the direction $d$ near $a$).
This defines all the points of maximal decay $\apple\subset \cI$.
(The tame circle $\<0\>$ has no points of maximal decay.) 

In turn, in the context of vector bundles, 
an \usm{irregular class} $\Th=\Th_a$ at $a$ is a finite multiset of Stokes circles at $a$. Thus $\Th$ can be written as a finite  
formal sum
$$\Th = \sum n_i I_i$$
where $n_i\in \IN_{>0}$ are the multiplicities and 
the $I_i$ are distinct Stokes circles at $a$.
Equivalently $\Th$ is the data of a map $\cI\to \IN$ 
constant on each Stokes circle, with compact support (mapping all but a finite set of Stokes circles to $0$).
The rank of $\Th=\sum n_iI_i$ is the integer
$$\Rk(\Th)=\sum n_i\Ram(I_i).$$
Thus a rank $n$ irregular class is an irregular class $\Th$
with $\Rk(\Th)=n$.
The irregular class of a connection can be read from its exponential factors 
(see e.g. \cite{BJLformal} Thm. I).

The support of an irregular class $\Th=\sum n_iI_i$ is the 
set $\II=\bigcup I_i\subset \cI$  of Stokes circles present.
It is a finite cover $\pi:\II\to \d$. 
Thus for any $d\in \d$ the fibre $\II_d$ of $\II$ is a finite set of Fabry functions (on the germ of sector at $a$ spanning $d$).

If $q_1,q_2\in \II_d$ are a pair of Fabry functions 
in the fibre $\II_d$ then we will write 
$$q_1 \,\newprec_d \, q_2$$
and say ``there is a Stokes arrow from $q_2$ to $q_1$'' 
if $q_1-q_2\in \apple$ is a point of maximal decay. 
Thus any irregular class $\Th$ determines a finite set 
\beq
\cQ_d(\Th) = \{(q_1,q_2)  \in \II_d\times \II_d \st 
q_1 \newprec_d  q_2\}
\eeq
of Stokes arrows, the Stokes quiver of $\Th$ at $d$, and 
putting all these together yields the 
Stokes quiver $\cQ(\Th)=\bigsqcup_{d\in \d} \cQ_d$ of $\Th$ at 
$a$ (it is a finite set of arrows).

\begin{defn}\label{defn: sing dirns}
The \usm{singular directions} $\IA(\Th)\subset \d$ 
at $a$ of an irregular class $\Th$ at $a$
are the directions underlying the Stokes arrows:
$$ \IA(\Th) = \{d\in \d \st \cQ_d(\Th) \neq \emptyset \}\subset \d.$$
\end{defn}
This is an intrinsic version of 
the definition  of \cite{MR91, L-R91, L-R94}.

In turn a rank $n$ wild Riemann surface is a triple
$$\bSi=(\Si,\ba,\Th)$$
where  $\Si$ is a compact Riemann surface, 
$\ba\subset \Si$ is a finite subset and 
$\Th=\{\Th_a\st a\in \ba\}$ is the data of a rank $n$ irregular class $\Th_a$ for each $a\in \ba$.

\begin{defn}
The \usm{topological triple} $(S,\ba,\IA)$ 
of a rank $n$ wild Riemann surface $\bSi=(\Si,\ba,\Th)$
is defined by taking $S$ to be the real $2$ manifold underlying 
$\Si$, and taking $\IA=\bigcup_{a\in \ba} \IA_a$
to be all the singular directions, so that 
$$\IA_a = \IA(\Th_a) \subset \d_a  $$
is the set of singular directions of $\Th_a$ at $a$,
from Defn. \ref{defn: sing dirns}.
\end{defn}

\begin{defn}
Let $\bSi=(\Si,\ba,\Th)$ be a rank $n$ wild Riemann surface
let  $(S,\ba,\IA)$ be the underlying {topological triple} 
of $\bSi$, and choose some basepoints $\bfb \subset \wh S$. 
The fundamental groupoid
$$
\Pi_1(\bSi,\bfb):= \Pi_1((S,\ba,\IA),\bfb)$$
of the wild Riemann surface is defined to be 
the fundamental groupoid of the underlying {topological triple},  
from Defn. \ref{defn: pi1 of toptrip}.
\end{defn}

This definition is the same as the definition of the groupoids 
$\Pi$ defined  in \cite{gbs} p.39 and \cite{twcv} \S5, but now we have a proof they are intrinsically defined.

The argument in \cite{tops} shows that 
a connection on $\bSi$ canonically determines a
local system $\IV$ on the auxiliary surface 
$\wt \Si$ (for any choice of cilia), the Stokes local system of the connection 
(in brief the Stokes gradings on either side of the cilia can be glued across 
each cilia using the wild monodromy isomorphisms 
of \cite{tops}  Lem. 3.2 \S3.4---beware that the last line of the proof there should say ``which is {\em in} the unipotent radical'' ). 
The transport of the Stokes local system $\IV$
defines a Stokes representation
$$\rho : \Pi_1(\bSi,\bfb) \to \GL_n(\IC)$$
for any choice of framings of $\IV$ at the basepoints $\bfb$ 
(using graded framings at the tangential basepoints, as in 
\cite{tops} \S13.2).

For example if $\bSi$ has  genus $g$, there are $m=\#\ba$
marked points and $r_i$ singular directions at the $i$th point,
then the global wild monodromy relation takes the form:
\beq
\mu_1\cdots \mu_m[A_1,B_1]\cdots[A_g,B_g]=1
\eeq
where
$$\mu_i=C_i^{-1}h_i S^{(i)}_{r_i}\cdots S^{(i)}_2S^{(i)}_1 C_i$$
for suitable paths generating $\Pi_1(\bSi,\bfb)$,  
if we take one tangential basepoint 
at each marked point and one internal basepoint, so 
$\bfb_\d=(b_1,\ldots,b_m), \bfb^\circ =b$.  
Here $h_i$ is the $i$th formal monodromy, $S^{(i)}_j$
is the $j$th Stokes matrix at $a_i$, and $[A,B]=ABA^{-1}B^{-1}$
is the multiplicative commutator. 
The element $\mu_i$ is now familiar as the $G$-moment map on 
the fission spaces \cite{saqh, fission, gbs, twcv} and
the paradigmatic example of such a relation is (2.46) in \cite{JMU} ($g=0$ with generic irregular classes at the poles, 
and $\bfb=\bfb_\d$).

\subsection{Wild Riemann surfaces for other structure groups}

Similarly one may define wild Riemann surfaces $\bSi$ for any 
complex reductive group $G$ as in \cite{gbs, twcv} 
(generalising the rank $n$ case with   $G=\GL_n(\IC)$ above).
Taking their singular directions 
(as in \cite{gbs} Defn. 7.2 and \cite{twcv} \S3.8)
determines a topological triple, 
and thus defines their fundamental groupoids $\Pi_1(\bSi,\bfb)$.
Thus we now have a proof that the  
groupoids $\Pi$ defined  in \cite{gbs} p.39 and \cite{twcv} \S5 
are intrinsically defined
(improving the earlier approaches \cite{JMU, smid, saqh} in the generic setting to house the Stokes data).
These fundamental groupoids   
were used in op. cit. to construct the wild 
representation varieties $\cR=\Hom_\IS(\Pi_1(\bSi,\bfb),G)$ 
as %
complex q-Hamiltonian algebraic varieties, and in turn  the
Poisson wild character varieties $\MB(\bSi)=\cR / \bH$ and 
the symplectic wild character varieties 
$$\MB(\bSi,\cC) \subset \MB(\bSi)$$
i.e. the representation varieties and 
character varieties of the wild Riemann surface
(generalising the well-known tame setting of 
open Riemann surfaces, which appears when 
only the tame Stokes circle $\<0\>$ is present 
in any of the irregular classes).

\begin{rmk}
The definitions of irregular classes and 
singular directions in  
\cite{twcv} (\S3.5, \S3.8) work verbatim for any connected complex linear algebraic group $G$, not necessarily reductive.
If $G$ is a connected complex linear algebraic group, and 
$\cG\to \Si\setminus \ba$ is a local system of groups (with each fibre $\cong G$), we can define a $\cG$-wild Riemann surface as a triple 
$\bSi=(\Si,\ba,\Th)$ where $\Th=\{\Th_a\st a\in \ba\}$
is the data of $\cG$-irregular class 
$\Th_a$ at $a$ for each $a\in \ba$, 
i.e. the class of a graded 
$\cG_a$ local system, 
in the sense of \cite{twcv} \S3.5 Defn. 7 
(where $\cG_a$ is the restriction of $\cG$ 
to the boundary circle $\d_a$ at $a$).
In turn a $\cG$-wild Riemann surface $\bSi$ has a finite number of singular directions $\IA$ (defined as in \cite{twcv} \S3.8, where the Stokes groups have non-zero dimension)
and so determines a topological triple and thus has a well-defined fundamental groupoid $\Pi_1(\bSi)$.
\end{rmk}

\section{Conclusion/Outlook}

Thus any wild Riemann surface $\bSi$ has a well-defined fundamental groupoid. If there are enough basepoints (at least one tangential basepoint at each irregular singular point)
then the notion of Stokes representation can be 
axiomatised 
(as in \cite{gbs} \S8 SR1,2) and \cite{twcv} Defn. 18) 
to define the wild representation varieties, 
and the  wild character varieties. %
We focussed on the case of compact Riemann surfaces, 
but the novelty in the story is local at each marked point, so works the same in the noncompact case (with $\ba$ any discrete subset). For example taking $\Si$ to be a disk with one marked point then the wild representation varieties are  the fission spaces \cite{saqh, fission, gbs, twcv} 
(denoted $\wt \cC/L$ or $\cA$ there)
if there are two basepoints, one of which is tangential (and if the irregular class just has one level).
They are used in op. cit. as building blocks to construct the  global wild character varieties algebraically, via the q-Hamiltonian fusion product, 
but can be assembled arbitrarily to yield the fission varieties.

\appendix

\section{Tangential punctures and weak homotopy equivalences}\label{Apx: weakhtpy}

This section explains how to relate the two versions of auxiliary surface defined in \S\ref{sn: top setup} and thus canonically 
identify their fundamental groupoids.
It expands the following remark from \cite{by-poly}:
\begin{figure}[htbp]
    \centering
    \setlength{\fboxsep}{2pt} %
    \setlength{\fboxrule}{1pt} %
    \fbox{\includegraphics[width=0.9\textwidth]{Rmk25.png}}
\end{figure}

\noindent
where [11] is \cite{gbs} and [14] is \cite{tops}.
It is closely 
related to the Mathoverflow discussion 
\cite{MO-hatcher}  (already cited in this context in \cite{tops}). 
The details in this appendix were written with some help from Gemini.

We first examine how gluing open intervals together away from a finite set of points produces non-Hausdorff spaces with rich fundamental groups, and how they relate to punctured manifolds via weak homotopy equivalences.

First recall the notion of weak homotopy equivalence 
(see e.g. \cite{McCord1966}):
\begin{defn}[Weak Homotopy Equivalence]
A continuous map $f: X \to Y$ between topological spaces is called a \emph{weak homotopy equivalence} if:
\begin{enumerate}
    \item The induced map on path components 
    $f_*: \pi_0(X) \to \pi_0(Y)$ is a bijection.
    \item For every basepoint $b \in X$ and every integer $n \geq 1$, the induced homomorphism
    \[
        f_*: \pi_n(X, b) \xrightarrow{\;\cong\;} \pi_n(Y, f(b))
    \]
    is an isomorphism of groups.
\end{enumerate}
\end{defn}

\subsection{Interval with Two Origins}
Let $X$ be the quotient of two copies %
of the interval 
$I=(-1, 1)$ glued at all nonzero points, 
leaving two distinct origins $0_A$ and $0_B$.
\begin{itemize}
    \item \textbf{Failure of Classical Seifert--van Kampen:} Covering $X$ by $U = X \setminus \{0_B\} \cong I$ and 
    $V = X \setminus \{0_A\} \cong I$ yields a \emph{disconnected} intersection $U \cap V = (-1, 0) \cup (0, 1)$.
    \item \textbf{Computation via Fundamental Groupoids:} Applying Brown's groupoid version of the Seifert--van Kampen theorem \cite{Brown1967, Brown2006} with the set of basepoints $S = \{x_-, x_+\}$, where $x_- \in (-1, 0)$ and $x_+ \in (0, 1)$, there is a unique homotopy class of paths $a$ from $x_-$ to $x_+$ in $U$ (passing through $0_A$) and a unique class $b$ in $V$ (passing through $0_B$). Since $U \cap V$ has no paths between $x_-$ and $x_+$, the pushout of fundamental groupoids imposes no relation between $a$ and $b$. Thus, the loop $a \cdot b^{-1}$ generates
    \[
        \pi_1(X, x_+) \cong \mathbb{Z}.
    \]
    \item \textbf{Weak Equivalence Model:} Projecting 
    the punctured square $I^2 \setminus \{(0,0)\} \to X$ 
    via $(x,y) \mapsto x$ (if $x \neq 0$), 
    $(0, y>0) \mapsto 0_A$, and $(0, y<0) \mapsto 0_B$ 
    gives a fiber bundle with contractible fibers, showing 
    $\pi_1(X) \cong \pi_1(I^2\setminus \{(0,0)\}) \cong \mathbb{Z}$.
\end{itemize}

\subsection{A Circle and a Closed Disk Glued Away from One Boundary Point}
Let $D^2$ be the closed unit disk, and let $Z$ be obtained by gluing a circle $S^1$ to the boundary $\partial D^2$ everywhere except  two points $p_A\in \partial D^2, p_B\in S^1$.  
We may view $Z = D^2 \cup \{p_B\}$ as a closed disk $D^2$ together with an extra boundary point $p_B$. 
Note that  $p_A,p_B$ are not symmetric (as they would be if we had glued two closed disks). 
\begin{itemize}
    \item \textbf{Via Seifert--van Kampen:} Take $U = Z \setminus \{p_A\}$ and $V = Z \setminus \{p_B\}$. Then $U$ deformation retracts onto $S^1$ ($\pi_1(U) \cong \mathbb{Z}$), $V \cong D^2$ is contractible, and $U \cap V = D^2 \setminus \{p_A\}$ is convex and contractible. Hence
    \[
        \pi_1(Z) \cong \mathbb{Z} *_{\{1\}} \{1\} \cong \mathbb{Z}.
    \]
    Geometrically, filling in $\partial D^2$  to form $D^2$ trivializes the generator $a$ passing through $p_A$ (which can slide across the interior of the disk), while the generator $b$ passing through $p_B$ remains trapped.
\end{itemize}

\subsection{Weak Homotopy Equivalence for a Punctured Disk}

We first prove that $Z = D^2 \cup \{p_B\}$ is weakly homotopy equivalent to a closed disk $D^2 \setminus \{q\}$ missing a single interior point $q$.
We will use the following result: 

\begin{thm}[McCord's Theorem {\cite[Theorem~6]{McCord1966}}]
Let $f: X \to Y$ be a continuous map, and let $\mathcal{U}$ be a \emph{basis-like} open cover of $Y$ (meaning that whenever $y \in U \cap V$ with $U, V \in \mathcal{U}$, there exists $W \in \mathcal{U}$ such that $y \in W \subseteq U \cap V$; in particular, this holds whenever $\mathcal{U}$ is closed under finite intersections). If the restriction
\[
    f|_{f^{-1}(U)}: f^{-1}(U) \longrightarrow U
\]
is a weak homotopy equivalence for every $U \in \mathcal{U}$, then $f: X \to Y$ is a weak homotopy equivalence.
\end{thm}

Model the closed disk as the square $D^2 = [-1,\,1] \times [0,\,2]$, with an interior puncture at $q = (0, 1)$. 
Identify $Z = D^2 \cup \{p_B\}$ with the square 
$[-1,\,1] \times [0,\,2]$ together with the extra boundary 
point $p_B$, where $p_A = (0, 0)$ and a basis of open neighborhoods of $p_B$ is given by
\[
    W_{\epsilon, \delta} = \{p_B\} \cup \Big( \big((-\epsilon, \epsilon) \setminus \{0\}\big) \times [0, \delta) \Big), \qquad \epsilon, \delta > 0.
\]

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.55, >=Stealth]

    \begin{scope}[shift={(0,0)}]
        \fill[blue!10] (-1,0) rectangle (1,1.5);
        \fill[gray!10] (-1,1.5) rectangle (1,2);

        \draw[thick] (-1,0) rectangle (1,2);

        \draw[dashed, gray] (-1,1.5) -- (1,1.5) node[right, black, font=\footnotesize] {$y=\frac{3}{2}$};

        \draw[ultra thick, red] (0,0) -- (0,0.95);
        \draw[ultra thick, teal] (0,1.05) -- (0,1.5);
        \draw[thick, black] (0,1.5) -- (0,2);

        \fill[white] (0,1) circle (1.5pt);
        \draw[thick, black] (0,1) circle (1.5pt) node[right=2pt, font=\footnotesize] {$q=(0,1)$};

        \draw[->, blue!70!black, thin] (-0.6, 1.3) -- (-0.6, 0.15);
        \draw[->, blue!70!black, thin] (0.6, 1.3) -- (0.6, 0.15);
        \draw[->, red, thin] (-0.15, 0.65) -- (-0.03, 0.35);

        \node[below, font=\small] at (0,-0.25) {$D^2 \setminus \{q\} = [-1,\,1]\times[0,\,2] \setminus \{(0,1)\}$};
        \node[left, red, font=\scriptsize] at (0,0.45) {$f^{-1}(p_B)$};
        \node[right, teal, font=\scriptsize] at (0,1.28) {$f^{-1}(p_A)$};
    \end{scope}

    \draw[->, thick] (1.6, 1) -- (2.6, 1) node[midway, above, font=\small] {$f$};

    \begin{scope}[shift={(4.0,0)}]
        \fill[gray!10] (-1,0) rectangle (1,2);
        \draw[thick] (-1,0) rectangle (1,2);

        \draw[ultra thick, blue!70!black] (-1,0) -- (1,0);

        \draw[thick, black] (0,0) -- (0,2);

        \fill[teal] (0,0) circle (2pt) node[above right, font=\footnotesize] {$p_A=(0,0)$};

        \fill[red] (0,-0.32) circle (2pt) node[below, font=\footnotesize] {$p_B$ (doubled origin)};
        \draw[dotted, red, thick] (0,-0.28) -- (0,-0.04);

        \node[below, font=\small] at (0,-0.65) {$Z = D^2 \cup \{p_B\}$};
    \end{scope}

\end{tikzpicture}
\caption{The continuous projection $f: D^2 \setminus \{q\} \to Z$ crushes the strip $0 \leq y \leq \frac{3}{2}$ vertically onto the bottom boundary, sending the segment below $q$ to $p_B$ and the segment immediately above $q$ to $p_A$.}
\end{figure}

\begin{prop}\label{prop:disk}
Define $f: D^2 \setminus \{q\} \to Z$ by
\[
    f(x, y) = \begin{cases} 
        p_B & \text{if } x = 0 \text{ and } 0 \leq y < 1, \\ 
        (x, 0) & \text{if } \big(x \neq 0 \text{ and } 0 \leq y \leq \frac{3}{2}\big) \text{ or } \big(x = 0 \text{ and } 1 < y \leq \frac{3}{2}\big), \\ 
        (x, 4y - 6) & \text{if } \frac{3}{2} \leq y \leq 2. 
    \end{cases}
\]
Then $f$ is a weak homotopy equivalence. In particular, $\pi_1(Z) \cong \pi_1(D^2 \setminus \{q\}) \cong \mathbb{Z}$ and $\pi_n(Z) = 0$ for all $n \geq 2$.
\end{prop}

\begin{proof}
First, $f$ is continuous: the piecewise definitions agree along $y = \frac{3}{2}$, and for any basic open neighborhood $W_{\epsilon, \delta}$ of $p_B$, its preimage is
\[
    f^{-1}(W_{\epsilon, \delta}) = \Big( (-\epsilon, \epsilon) \times \Big[0, 1 + \frac{\delta}{4}\Big) \Big) \setminus \{(0, 1)\},
\]
which is open in $D^2 \setminus \{q\}$.

Consider the open cover $\mathcal{U} = \{U, V, U \cap V\}$ of $Z$, where $U = Z \setminus \{p_A\}$ and $V = Z \setminus \{p_B\}$. Clearly, $\mathcal{U}$ is closed under finite intersections and hence basis-like:
\begin{enumerate}
    \item \textbf{Over $V = Z \setminus \{p_B\}$:} $V = [-1,\,1] \times [0,\,2]$ is convex and contractible, while $f^{-1}(V) = \big([-1,\,1] \times [0,\,2]\big) \setminus \big(\{0\} \times [0,\,1]\big)$ is star-shaped with respect to $(0, 2)$ and therefore contractible.

    \item \textbf{Over $U \cap V = Z \setminus \{p_A, p_B\}$:} $U \cap V = D^2 \setminus \{(0, 0)\}$ is convex and contractible, while $f^{-1}(U \cap V) = \big([-1,\,1] \times [0,\,2]\big) \setminus \big(\{0\} \times [0, \frac{3}{2}]\big)$ is star-shaped with respect to $(0, 2)$ and contractible.

\item \textbf{Over $U = Z \setminus {p_A}$:} Both $U$ and $f^{-1}(U) = \big([-1,,1] \times [0,,2]\big) \setminus \big({0} \times [1, \frac{3}{2}]\big)$ deformation retract radially from $(0, 1)$ onto the outer boundary $\partial([-1,,1] \times [0,,2]) \cong S^1$, and $f$ maps the outer boundary of $f^{-1}(U)$ homeomorphically onto the boundary circle of $U$.
\end{enumerate}
By McCord's Theorem \cite[Theorem~6]{McCord1966}, $f$ is a weak homotopy equivalence.
\end{proof}
\begin{rmk}[Non-Existence of a True Homotopy Equivalence]
Although $Z$ and $D^2 \setminus {q}$ are weakly homotopy equivalent, they are \emph{not} homotopy equivalent. Following Hatcher's argument for the line with two origins \cite{MO-hatcher}, any continuous map $g: Z \to Y$ into a Hausdorff space $Y$ must satisfy $g(p_A) = g(p_B)$ because $p_A$ and $p_B$ cannot be separated by disjoint open neighborhoods. Consequently, $g$ factors through the Hausdorff quotient $Z / (p_A \sim p_B) \cong D^2$, which is contractible, forcing $g_*: \pi_1(Z) \to \pi_1(Y)$ to be trivial.
\end{rmk}
\subsection{Generalization to Compact Surfaces with Single Circle Boundary}
We now generalize Proposition~\ref{prop:disk} to an arbitrary compact surface with a single boundary circle and $k$ doubled boundary points.
\begin{thm}\label{thm:surface}
Let $X$ be a compact real surface whose boundary $\partial X = S$ is a single circle. Choose a finite subset $A = {a_1, \dots, a_k} \subset S$, and let $X'$ be the space obtained by gluing a second copy $S'$ of $S$ to $\partial X$ everywhere except at the points of $A$. Choose an injective map from $A$ onto a subset $B = {q_1, \dots, q_k} \subset \operatorname{int}(X)$, and choose pairwise disjoint embedded paths $\gamma_1, \dots, \gamma_k$ in $X$ such that each $\gamma_i$ connects $a_i \in S$ to $q_i \in B$ (meeting $S$ only at $a_i$). Let $Y = X \setminus B$. Then for any basepoint $b \in Y$, the paths $\gamma_1, \dots, \gamma_k$ determine an explicit weak homotopy equivalence $f: Y \to X'$ (with $f(b) = b$) and hence an isomorphism of fundamental groups
$f_*:\pi_1(Y,b)\cong \pi_1(X',b)$. 
\end{thm}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.25, >=Stealth]

    \fill[gray!8]
        (3.2, 0.85)
        .. controls (1.8, 1.35) and (0.2, 1.85) .. (-1.4, 1.75)
        .. controls (-2.8, 1.65) and (-3.4, 0.9) .. (-3.4, 0)
        .. controls (-3.4, -0.9) and (-2.8, -1.65) .. (-1.4, -1.75)
        .. controls (0.2, -1.85) and (1.8, -1.35) .. (3.2, -0.85)
        arc (-90:90:0.26 and 0.85) -- cycle;

    \draw[thick]
        (3.2, 0.85)
        .. controls (1.8, 1.35) and (0.2, 1.85) .. (-1.4, 1.75)
        .. controls (-2.8, 1.65) and (-3.4, 0.9) .. (-3.4, 0)
        .. controls (-3.4, -0.9) and (-2.8, -1.65) .. (-1.4, -1.75)
        .. controls (0.2, -1.85) and (1.8, -1.35) .. (3.2, -0.85);

    \draw[thick, fill=white]
        (-1.95, 0.12) .. controls (-1.55, 0.42) and (-0.95, 0.42) .. (-0.55, 0.12)
        .. controls (-0.95, -0.12) and (-1.55, -0.12) .. (-1.95, 0.12);
    \draw[thick] (-2.12, 0.22) .. controls (-2.02, 0.15) .. (-1.95, 0.12);
    \draw[thick] (-0.38, 0.22) .. controls (-0.48, 0.15) .. (-0.55, 0.12);

    \fill[blue!14, opacity=0.85]
        ({3.2 + 0.26*cos(54)}, {0.85*sin(54)})
        -- (1.85, 0.78) -- (1.85, 0.30)
        -- ({3.2 + 0.26*cos(18)}, {0.85*sin(18)})
        arc (18:54:0.26 and 0.85) -- cycle;
    \draw[dashed, blue!60!black]
        ({3.2 + 0.26*cos(54)}, {0.85*sin(54)})
        -- (1.85, 0.78) -- (1.85, 0.30)
        -- ({3.2 + 0.26*cos(18)}, {0.85*sin(18)});

    \coordinate (a1) at ({3.2 + 0.26*cos(36)}, {0.85*sin(36)});
    \coordinate (q1) at (2.25, 0.54);
    \draw[thick, red] (a1) -- (q1);
    \fill[black] (a1) circle (1.5pt) node[right=2pt, font=\scriptsize] {$a_1$};
    \fill[white] (q1) circle (1.5pt);
    \draw[thick] (q1) circle (1.5pt) node[left=1pt, font=\scriptsize] {$q_1$};
    \node[above, font=\scriptsize, red] at (2.78, 0.52) {$\gamma_1$};
    \node[above, font=\scriptsize, blue!60!black] at (2.15, 0.76) {$R_1$};

    \fill[blue!14, opacity=0.85]
        ({3.2 + 0.26*cos(-18)}, {0.85*sin(-18)})
        -- (1.85, -0.30) -- (1.85, -0.78)
        -- ({3.2 + 0.26*cos(-54)}, {0.85*sin(-54)})
        arc (-54:-18:0.26 and 0.85) -- cycle;
    \draw[dashed, blue!60!black]
        ({3.2 + 0.26*cos(-18)}, {0.85*sin(-18)})
        -- (1.85, -0.30) -- (1.85, -0.78)
        -- ({3.2 + 0.26*cos(-54)}, {0.85*sin(-54)});

    \coordinate (a2) at ({3.2 + 0.26*cos(-36)}, {0.85*sin(-36)});
    \coordinate (q2) at (2.25, -0.54);
    \draw[thick, red] (a2) -- (q2);
    \fill[black] (a2) circle (1.5pt) node[right=2pt, font=\scriptsize] {$a_2$};
    \fill[white] (q2) circle (1.5pt);
    \draw[thick] (q2) circle (1.5pt) node[left=1pt, font=\scriptsize] {$q_2$};
    \node[below, font=\scriptsize, red] at (2.78, -0.52) {$\gamma_2$};
    \node[below, font=\scriptsize, blue!60!black] at (2.15, -0.76) {$R_2$};

    \draw[thick, dashed, blue!70!black] (3.2, 0.85) arc (90:270:0.26 and 0.85);
    \draw[very thick, blue!70!black] (3.2, -0.85) arc (-90:90:0.26 and 0.85);
    \node[right, blue!70!black, font=\small] at (3.55, 0) {$\partial X = S$};

    \fill[black] (0.4, 0) circle (1.8pt) node[below, font=\small] {$b \in Y$};

    \node[font=\small] at (-1.2, -1.05) {$X$};

\end{tikzpicture}
\caption{Disjoint tubular neighborhoods $R_1, \dots, R_k$ anchored along the boundary circle $\partial X = S$, surrounding the embedded paths $\gamma_1, \dots, \gamma_k$ from $a_i \in S$ to the interior punctures $q_i \in B$.}
\end{figure}

\begin{proof}
Since $S' \setminus {a_1', \dots, a_k'}$ is glued identically to $\partial X \setminus {a_1, \dots, a_k}$, we may identify $X' = X \cup {a_1', \dots, a_k'}$, where each extra point $a_i'$ shares the punctured boundary neighborhoods of $a_i \in \partial X$.
\medskip
\noindent\textbf{Step 1: Disjoint Tubular Neighborhoods.}
Because $X$ is a compact surface and the embedded arcs $\gamma_1, \dots, \gamma_k$ are compact, pairwise disjoint, and avoid the basepoint $b$, we may choose pairwise disjoint closed rectangular neighborhoods $R_1, \dots, R_k \subset X \setminus {b}$ around $\gamma_1, \dots, \gamma_k$ together with homeomorphisms
such that for each $i = 1, \dots, k$:
\begin{enumerate}
\item $\varphi_i(R_i \cap \partial X) = [-1,,1] \times {0}$, while $\varphi_i^{-1}\big(({-1, 1} \times (0, 2]) \cup ([-1, 1] \times {2})\big) \subset \operatorname{int}(X)$,
\item $\varphi_i(a_i) = (0, 0)$, $\varphi_i(q_i) = (0, 1)$, and $\varphi_i(\gamma_i) = {0} \times [0,,1]$.
\end{enumerate}
\medskip
\noindent\textbf{Step 2: Global Tapered Projection Map.}
Define the tapering height function $h: [-1, 1] \to [0, \frac{3}{2}]$ by $h(x) = \frac{3}{2}(1 - |x|)$. Define $f: Y \to X'$ to be the identity on $Y \setminus \bigcup_{i=1}^k R_i$, and on each punctured neighborhood $R_i \setminus {q_i}$ set
Observe that $h(\pm 1) = 0$, so along the vertical sides $x = \pm 1$ the third branch yields $\varphi_i^{-1}(\pm 1, y)$, and along the top edge $y = 2$ it yields $\varphi_i^{-1}(x, 2)$. Thus $f$ restricts to the identity along the entire interior boundary $\partial R_i \setminus \operatorname{int}(\partial X)$, so $f: Y \to X'$ is globally continuous with $f(b) = b$.
\medskip
\noindent\textbf{Step 3: Application of McCord's Theorem.}
Consider the open cover $\mathcal{U}$ of $X'$ consisting of:
\begin{itemize}
\item $U_0 = X' \setminus {a_1, \dots, a_k}$,
\item $V_i = \varphi_i^{-1}\big((-1, 1) \times [0, 2)\big)$ for each $i = 1, \dots, k$, and
\item $W_i = U_0 \cap V_i = V_i \setminus {a_i}$ for each $i = 1, \dots, k$.
\end{itemize}
Since the rectangles $R_i$ are pairwise disjoint, $V_i \cap V_j = \emptyset$ for $i \neq j$, so $\mathcal{U}$ is closed under finite intersections and hence basis-like.
\begin{enumerate}
\item \textbf{Over each $V_i$:} $V_i \cong (-1, 1) \times [0, 2)$ is convex and contractible, while $f^{-1}(V_i) = V_i \setminus \varphi_i^{-1}({0} \times [0, 1])$ is star-shaped with respect to $\varphi_i^{-1}(0, \frac{7}{4})$ and therefore contractible.
\item \textbf{Over each $W_i = U_0 \cap V_i$:} $W_i = V_i \setminus {a_i}$ is convex and contractible, while $f^{-1}(W_i) = V_i \setminus \varphi_i^{-1}({0} \times [0, \frac{3}{2}])$ is star-shaped with respect to $\varphi_i^{-1}(0, \frac{7}{4})$ and contractible.
\item \textbf{Over $U_0 = X' \setminus {a_1, \dots, a_k}$:} Removing the boundary points $a_1, \dots, a_k$ allows $U_0$ to deformation retract onto $X \setminus \bigcup_{i=1}^k \varphi_i^{-1}\big((-1, 1) \times [0, 1)\big) \simeq X$, while $f^{-1}(U_0) = X \setminus \bigcup_{i=1}^k \varphi_i^{-1}\big({0} \times [1, \frac{3}{2}]\big)$ deformation retracts radially outward from the slits $\varphi_i^{-1}({0} \times [1, \frac{3}{2}])$ onto $X \setminus \bigcup_{i=1}^k \operatorname{int}(R_i) \simeq X$. Since $f$ is the identity outside $\bigcup R_i$ and maps the bottom boundary of each $R_i$ across $\partial X \cup {a_i'}$ in the same homotopy class relative to $\varphi_i^{-1}(\pm 1, 0)$, the restriction $f|{f^{-1}(U_0)}: f^{-1}(U_0) \to U_0$ is a homotopy equivalence.
\end{enumerate}
By McCord's Theorem \cite[Theorem~6]{McCord1966}, $f: Y \to X'$ is a weak homotopy equivalence. In particular, $f_*: \pi_1(Y, b) \to \pi_1(X', b)$ is an isomorphism.
\end{proof}

Of course this works the same with any number of boundary circles (and it is easy to translate this into the language of cilia used previously).

Also it follows that 
the (full) fundamental groupoid of any wild Riemann surface
is defined intrinsically, since 
a  weak homotopy equivalence 
yields an equivalence of full fundamental groupoids 
(a proof of this is written 
by Stefan Hamcke
\href{https://math.stackexchange.com/questions/1585545/does-a-weak-homotopy-equivalence-induce-an-equivalence-of-categories-on-the-fund}{(here)}, \href{https://web.archive.org/web/20210414142119/https://math.stackexchange.com/questions/1585545/does-a-weak-homotopy-equivalence-induce-an-equivalence-of-categories-on-the-fund}{(2)}).

\acknowledgments{
As a graduate student, the author learnt the idea that Stokes matrices give a generalisation of a fundamental group representation from a lecture of Hermann Flaschka in Luminy in 1996, and from the paper \cite{JMU} of Jimbo--Miwa--Ueno.
After  discovering the papers 
\cite{MR91, L-R94} (via a remark in \cite{Var96})  
the general picture became clear.  
This viewpoint underlies almost all of the author's work on the geometry of spaces of Stokes data.
The idea that one should 
{\em define} such groupoids as 
fundamental groupoids of the wild Riemann surface 
first appeared explicitly in \cite{by-poly}.
The impetus to write this note was to fully address
a question of the referee of \cite{gbs}: 
``{\em What are those eyelashes for?}''
}

\renewcommand{\baselinestretch}{1}    
\normalsize
\bibliographystyle{amsplain}    \label{biby}
\bibliography{../thesis/syr}

\vspace{0.5cm} 

\noindent
Universit\'e Paris Cit\'e, Sorbonne Universit\'e,
CNRS, IMJ-PRG, F-75013 Paris, France. \\
\noindent
boalch@imj-prg.fr 
\hfill
\url{https://webusers.imj-prg.fr/~philip.boalch/}

\end{document}